\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Cl}{\operatorname{Cl}}

\title{A Uniform Bound on Capitulation Depth in Multivariable Iwasawa Towers}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In any fixed $\Z_p^d$-extension, every ordinary $p$-ideal class of order dividing $p^a$ that eventually capitulates already capitulates after at most $a+c$ simultaneous steps in all directions, with $c$ uniform over finite intermediate fields. The coefficient of $a$ is optimal in a fixed $\Z_{37}^2$-extension of $\Q(\mu_{37})$.
\end{abstract}
\begin{theorem}
Let $K_\infty/K$ be a $\Z_p^d$-extension of number fields, $d\ge1$, with group $\Gamma$. For open $U\subset\Gamma$, put $A_U=\Cl(K_\infty^U)[p^\infty]$, and let $C_U$ be the kernel of the map from $A_U$ to the direct limit under extension of ideals. There is $c\ge0$ such that for all $U$ and $a\ge1$,
\[
 C_U[p^a]=\ker(A_U[p^a]\longrightarrow A_{p^{a+c}U}).
\]
For $k\ge c$ the extension kernel contains $C_U[p^{k-c}]$ and is contained in $C_U[p^{dk}]$.
\end{theorem}

\section{Algebraic reduction}
Write $\Lambda=\Z_p[[\Gamma]]$, $I_U=(u-1:u\in U)$ and $R_U=\Lambda/I_U$. For a finite type $\Lambda$-module $M$, set $T_U(M)=(M/I_UM)[p^\infty]$, with extension defined by multiplication by the sum over representatives of $U/V$ for $V\subset U$. Use the dual $\operatorname{Hom}_{\Z_p}(-,\Q_p/\Z_p)$. Fix a finite presentation with matrix $D$, set $B=\operatorname{coker}(D^{\mathsf t})$, and let $B_0$ be the common kernel of specialization to $B\otimes_{\Lambda,\chi}\overline{\Q}_p$ over all finite-order continuous characters. Put $Q=B/B_0$.

The perfect pairing on $R_U$ given by the coefficient of the identity in a product makes $D_U^{\mathsf t}$ adjoint to $D_U$. Smith normal form on the underlying finite free $\Z_p$-modules therefore identifies $T_U(M)^\vee$ with $T_U(B)$. Explicitly, for respective torsion representatives $x,y$, solve $Dz=x$ over $\Q_p$ at level $U$ and take the identity coefficient of $z^{\mathsf t}y$ modulo $\Z_p$; $y$ belongs to the rational adjoint image. Under this pairing trace is adjoint to projection. The inverse limit of $B/I_UB$ is $B$: the ideals for the cofinal standard sequence converge to zero in the maximal-ideal topology, and compactness gives surjectivity. Rational character decomposition at each level then identifies the inverse limit of $T_U(B)$ with $B_0$. If $C_U(M)$ denotes the kernel of eventual extension on $T_U(M)$, exact duality gives
\[
 C_U(M)^\vee = T_U(B)/\operatorname{im}(B_0)=T_U(Q).
\]
The second equality uses that the kernel of $B/I_UB\to Q/I_UQ$ is finite and hence torsion. These identifications respect extension and projection as dual maps: each kernel maps into the corresponding kernel at deeper levels.

\begin{lemma}
There exists an embedding $Q\subset D'$ into a finite direct sum of modules of the form $\mathcal O_\eta[[L]]$, where $\Gamma=H\oplus L$ and $H$ acts by a finite-order character $\eta$. For some $b_0$, for every open $U\subset p^{b_0}\Gamma$ and every $h\ge1$, $D'/I_U^hD'$ is $\Z_p$-free.
\end{lemma}
\begin{proof}
Let $P$ present $B$. The rank strata $\operatorname{rank}P(\chi)\le r$ are simultaneous zero loci of minors. By Monsky's theorem \cite{monsky}, these are finite unions of character flats $\chi|_H=\eta$. Intersections of flats have that form after a finite decomposition obtained by saturating the sum of their defining subgroups. For each flat of the rank-$\le r$ locus, take all $(r+1)$-minors formed by adjoining a column $z$ to $P$ and using $z$. In $\mathcal O_\eta[[L]]$, the $(r+1)$-minors of $P$ vanish because they vanish at every finite character of the flat; finite group-ring projections detect zero. The new minors thus define linear maps from $B$. Their joint kernel is $B_0$: at each character use its actual rank, with the full-row-rank case giving zero cokernel already.

Choose $b_0$ so that all $\eta$ kill $p^{b_0}H$. For a summand of $D'$ write $W$ for the projection of $U$ to $L$. The lifts of $W$ give a character of $W$ by applying $\eta$ to the $H$-coordinates; this is well-defined since $U\cap H$ is killed by $\eta$. If $w_i$ generate $W$ and the lift character has values $\epsilon_i$, the ideal induced by $I_U$ is generated by $\epsilon_iw_i-1$. The summand is finite free over $\mathcal O_\eta[[W]]$, using coset representatives for $L/W$. The listed generators are a system of power-series variables over $\mathcal O_\eta$: the change from $w_i-1$ is invertible, with constant terms in the maximal ideal. The quotients by their ideal powers are therefore $\Z_p$-free.
\end{proof}

\section{The uniform estimate}
We give an argument that only needs uniform Artin--Rees in characteristic $p$ \cite{huneke}. It suffices first to take $U\subset p^{b_0}\Gamma$, since any class can be passed up $b_0$ steps without raising its order. Write $J=I_U$ and fix $Q_i=(Q:_{D'}p^i)$ for $i\ge0$. This ascending chain stabilizes at $i_0$. Apply uniform Artin--Rees to the finitely many images $\overline{Q_i}$ inside $D'/pD'$ over the regular complete characteristic-$p$ power-series ring $\Lambda/p$, obtaining $\ell$ with
\[
 \overline{Q_i}\cap \bar J^{\,h}(D'/pD')\subset
 \bar J^{\,h-\ell}\overline{Q_i}\qquad(h\ge\ell)
\]
for all $U$ and $i$. For $m\ge0$ define $W_m=\sum_{v=0}^m p^vJ^{p^{m-v}}D'$. The binomial coefficient estimate
$v_p\binom{p^m}{j}\ge m-v_p(j)$
shows $I_{p^mU}D'\subset W_m$, by applying it to a basis of $U$ and expanding each generator to its $p^m$-th power.

For $m$ large enough that $p^m-\ell\ge p^{m-1}$, any $x\in Q_i\cap W_m$ can be written $x=y+pz$, with $y\in J^{p^m-\ell}Q_i$ chosen by reduction modulo $p$. We have $z\in Q_{i+1}\cap W_{m-1}$: write $x=x_0+pw$ with $x_0\in J^{p^m}D'$ and $w\in W_{m-1}$, and use
\[
 x_0-y\in pD'\cap J^{p^{m-1}}D'=pJ^{p^{m-1}}D'.
\]
The equality follows from the lemma. Also $p^iy\in JQ$. If $z_0\in Q$ represents a torsion class modulo $I_{p^m U}Q$, then $z_0\in I_{p^mU}D'\subset W_m$ by the lemma. Take $m=a+i_0+b$ with fixed $b$ sufficiently large and repeat the step $a+i_0$ times. The accumulated terms are in $JQ$, and the final term lies in $p^{a+i_0}Q_{a+i_0}\subset p^aQ$. Thus the torsion class projects to $p^a(Q/I_UQ)$, and belongs to $p^a T_U(Q)$ since $Q/I_UQ$ is finite type over $\Z_p$.

Dualizing, the elements of $C_U(M)[p^a]$ map to zero after $a+i_0+b$ steps: their images lie in $C_{p^mU}(M)$ and pair trivially with its entire dual. Adding $b_0$ yields the desired constant for every open $U$. The complementary bound follows because projection after trace on $M/I_UM$ is multiplication by $p^{dk}$.

\section{Ordinary class groups}
Kataoka's Theorem 1.3 and Lemma 3.6 \cite{kataoka} provide a single finitely generated $\Lambda$-module $M$ with $T_U(M)\simeq A_U$ for every $U$, compatible with projections and traces. More precisely, the quotient of $M/I_UM$ by $A_U$ is the kernel of the augmentation on $\bigoplus_{v\in S}\Z_p[\Gamma/UI(v)]$, with $S$ the finite set of ramified primes and $I(v)$ the inertia groups. As this kernel is $\Z_p$-free, the identification applies to ordinary class groups even when inertia is proper or meets $U$ obliquely. The extension and norm maps are the transfer and projection furnished by the same construction. If just one prime ramifies and is totally ramified, this construction gives $M=X_{K_\infty}$, the unramified Iwasawa module, and $A_U=M/I_UM$. The algebraic estimate proves Theorem 1.

\section{Sharpness in a fixed arithmetic tower}
\begin{theorem}
For $p=37$ there is a single $\Z_p^2$-extension of $\Q(\mu_p)$ in which, for every sufficiently large $a$, some class of exact order $p^a$ in a standard layer first capitulates after exactly $a$ simultaneous steps.
\end{theorem}
\begin{proof}
Put $F=\Q(\mu_p)$ and $K=\Q(\mu_{p^\infty})$. The element $p$ is a cyclotomic $p$-unit, and its valuation at the unique prime above $p$ is $36$. The proof of Sharifi's Proposition 4.1 \cite{sharifi} gives a $\Z_p$-extension $E/F$ containing a $p$-th root of $p$. This is an abelian lift, not the successive radical tower. The first layers of $E$ and $K$ are distinct by Kummer theory and the same valuation. In $L=EK$, every degree-$p$ extension of $F$ is generated by a $p$-th root of $p^u\zeta_p^v$; it is totally ramified by the valuation if $u\not\equiv 0\bmod p$, and by the cyclotomic case otherwise. A proper closed inertia subgroup would have trivial image in an elementary cyclic quotient; hence inertia is all of $\operatorname{Gal}(L/F)$. No other prime ramifies in this $\Z_p^2$-extension. The norm from $F(p^{1/p})$ surjects on the $p$-class group by class field theory and total ramification. Sharifi's Theorem 3.2 now supplies the cup-product hypothesis (3) of his Proposition 3.3 with radicand $p$. As $L/K$ is a ramified $\Z_p$-extension containing $p^{1/p}$, that proposition gives $M=X_L$ finitely generated over $\Z_p$.

The relative class-number formula of Fung--Granville--Williams \cite{fgw}, equation (7), gives $h^-(F)=37$. In that formula the $16$-by-$16$ matrix with entries
$\lfloor ij/37\rfloor-\lfloor(i-1)j/37\rfloor$ for $3\le i,j\le18$
has determinant $37$. For an independent check via equation (3), with $P(t)=\sum_{j=0}^{35}(2^j\bmod 37)t^j$, the resultant of $t^{18}+1$ and $P(t)$ is $37\cdot74^{17}$. Thus the minus part $A_F^-$ has order $37$.

Extension on the minus parts in the cyclotomic tower is injective. In fact the capitulation kernel injects into first cohomology of units. The minus part of the completed units of the $m$-th cyclotomic layer is $\mu_{p^{m+1}}$, since a unit divided by its complex conjugate is a root of unity. The cyclic norm to the $n$-th layer on these roots is onto: the geometric sum of the action of $1+p^{n+1}$ has valuation $m-n$. For a finite cyclic-group module the two Tate cohomology groups have the same order, so first cohomology on the minus part vanishes. Class-group norms in this tower are onto by total ramification. If the orders of minus parts were bounded, norms would eventually be isomorphisms, as would the injective extension maps; their composition is multiplication by $p$, contradicting the presence of a nonzero $p$-group. Hence $X_K$ is infinite. Restriction $X_L\to X_K$ surjects because $L/K$ is totally ramified and its intersection with the maximal unramified abelian extension of $K$ is trivial. Thus $M$ has positive $\Z_p$-rank.

Let $U_n=p^n\operatorname{Gal}(L/F)$ and $I_n=I_{U_n}$. By the single-inertia case above $A_n=M/I_nM$. Split $M=T\oplus P$ over $\Z_p$ into its finite torsion and free lattice. For sufficiently large $n_0$, $U_{n_0}$ preserves this splitting and acts trivially on $T$ and $P/pP$, by continuity on finite quotients. For $g\in U_{n_0}$,
\[
 \sum_{j=0}^{p^k-1}g^j=p^kB_k(g),\qquad
 B_k(g)\in 1+p\operatorname{End}_{\Z_p}(P).
\]
Indeed, expanding in $g-1$ gives coefficients $\binom{p^k}{j+1}$ with valuation at least $k-v_p(j+1)$; for $j\ge1$, $j-v_p(j+1)\ge1$ at $p=37$. The commuting operators $B_k(g)$ and their inverses preserve $I_nP$. On the two basis directions of $U_n$ this gives $I_{n+k}P=p^k I_nP$, and transfer on $P$ is $p^{2k}$ times an automorphism preserving $I_nP$.

For primitive $x\in P$, its image in $A_n$ has order $p^{a_n}$ where $a_n=a_{n_0}+n-n_0$: this follows from $I_nP=p^{n-n_0}I_{n_0}P$ and the finite index of $I_{n_0}P$. Its extension is zero exactly when $p^{2k}x\in p^k I_nP$, or $k\ge a_n$. The exponents $a_n$ take every sufficiently large integer, proving the result.
\end{proof}

The finite-layer module and arithmetic tower are supplied by the cited work; the uniform quantitative depth and its attained coefficient are the conclusions here. The number of simultaneous steps does not measure the minimum degree of an arbitrary intermediate extension, and the constant in Theorem 1 may depend on the tower.

\noindent AI assistance was used.
\end{document}